\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[margin=1.00in,top=.86in,bottom=.86in]{geometry}
\usepackage{graphicx}
\usepackage{caption}
\pdftrailerid{}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Two Gaussian circulation limits for one Euler shear},pdfauthor={Mark Gladden - GPT-6 Astra}}
\title{\bfseries Two Gaussian circulation limits\\[2pt] for one Euler shear}
\author{Mark Gladden - GPT-6 Astra\\[3pt]\small EQP.ai research laboratory}
\date{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\can}{\mathrm{can}}
\DeclareMathOperator{\sinc}{sinc}
\numberwithin{equation}{section}
\begin{document}
\maketitle
\begin{abstract}
We construct one unforced Euler shear on the three-torus and a smooth embedded contractible loop for which Gaussian-filtered circulation has two distinct subsequential limits. At each width the same spatially filtered velocity transports the loop and is integrated around it. The unfiltered field is uniformly one-half H\"older in space. Its particle trajectories are unique, it satisfies local energy equality, and the Young circulation of every initially smooth loop is conserved. The two filtered histories converge uniformly in time along their respective sequences and differ at each positive time up to one. Their separation comes from a signed pairing of the second and third centered moments of a two-harmonic shear profile. For almost every horizontal translation of a vertical coordinate loop and each fixed positive time up to one, the empirical measures of circulation along either width sequence converge weakly to an arcsine law as the sample size grows. The two limits persist for the viscous shear along the dimensionless coupling in which viscosity is the sixteenth power of filter width. This does not select an unfiltered viscous circulation.
\end{abstract}

\section{What the filter measures}
Imagine marking a closed curve in a fluid and computing its circulation in two ways. In the first, follow the particles and integrate their velocity around the transported curve. In the second, average the velocity in space, use the averaged velocity to transport the marks, and integrate that same velocity around the resulting curve. The straight coordinate loop $(0,y,0)$ gives a simple test: its true circulation is zero, and its particles remain at height $z=0$. The second procedure nevertheless produces two different limiting histories as the averaging width tends to zero. A contractible loop inside a coordinate chart exhibits the same separation.

Work on $\T^3=(\R/2\pi\mathbb Z)^3$ with coordinates $(x,y,z)$ and $0\le t\le1$. Let $G_\ell$ denote the periodization of the centered Gaussian on $\R^3$ with covariance $\ell^2 I$. For a continuous velocity $v$, put $v_\ell=G_\ell*v$ and let $X^v_\ell$ solve the ordinary differential equation with this velocity, starting at the identity. For a smooth oriented closed curve $C$ in label space define
\begin{equation}
 \Gamma_\ell^v(C,t)=\oint_C v_\ell(t,X^v_\ell(t,q))\cdot\mathrm d_q X^v_\ell(t,q).
 \label{observable}
\end{equation}
Spatial smoothing makes \eqref{observable} a classical line integral for every $\ell>0$. We use $\Gamma_\can$ for the Young integral on the trajectory of the original field whenever it exists. Only the filter width varies; the Gaussian family and the underlying Euler field stay fixed.

Set $\alpha=5/7$, $\beta=7/10$, $\rho=10^{-4}$, $\varepsilon=1/4$ and $\phi_0=\pi/4$. Put $V(Y)=\sin Y+\varepsilon\sin 2Y$. For odd positive integers $K_m$ to be chosen, write $N_m=K_m^7$, $M_m=K_m^5$ and define the periodic profiles
\begin{align}
 U(y)&=\rho\sum_{m\ge1}M_m^{-1}V(N_my),\nonumber\\
 W(x)&=\sum_{m\ge1} M_m^{-\beta}\{\sin(M_m x+\phi_0)-\sin\phi_0\}.
 \label{ladders}
\end{align}
Thus $M_m=N_m^\alpha$, $N_mM_m^{-2\beta}=1$ and $W(0)=0$. Write $C_a(y)=(a,y,0)$, oriented in increasing $y$.

\begin{theorem}\label{main}
The frequencies in \eqref{ladders} can be chosen recursively, with arbitrarily large lower growth requirements, so that the following assertions hold for the \emph{one} velocity
\begin{equation}
 u(t,x,y,z)=(U(y),0,W(x-tU(y))). \label{shear}
\end{equation}
\begin{enumerate}
\item The profiles lie in $C^\alpha$ and $C^\beta$, respectively. The velocity belongs to $L^\infty_t C^{1/2}_x$, solves unforced incompressible Euler with zero pressure, and satisfies the exact local energy equality. Its particle flow is unique and volume preserving. Every smooth initial loop has constant canonical Young circulation.
\item There are real analytic histories $k_1,k_2$, vanishing at zero and satisfying $k_1(t)<k_2(t)<0$ for $0<t\le1$. For $c=1,2$,
\begin{equation}
 \sup_{a,t}\left|\Gamma_{c/N_m}^{u}(C_a,t)-
               k_c(t)\sin(2M_m a+2\phi_0)\right|\longrightarrow0.
 \label{uniform}
\end{equation}
In particular $\Gamma_{c/N_m}^{u}(C_0,\cdot)\to k_c$ uniformly, although $\Gamma_\can(C_a,t)=0$ for every $a,t$.
\item There exists a smooth embedded contractible loop $C_*$ with two straight sides of $y$-length $L>0$ for which, uniformly on $[0,1]$,
\begin{equation}
 \Gamma_{c/N_m}^{u}(C_*,t)-\Gamma_\can(C_*,0)
       \longrightarrow (L/\pi) k_c(t),\qquad c=1,2.
 \label{contr}
\end{equation}
\item For almost every $a$ and either $c$, the cluster set of the histories along these widths in $C([0,1])$ is $\{\lambda k_c:\ -1\le\lambda\le1\}$. For each fixed $0<t\le1$, the empirical measures of the first $n$ circulations converge weakly, as $n\to\infty$, to the arcsine law on $[-|k_c(t)|,|k_c(t)|]$.
\end{enumerate}
\end{theorem}

Section~\ref{sec:euler} identifies the conserved, unfiltered integral. Sections~\ref{sec:cell} and~\ref{sec:sign} compute the signed area of one pair of modes. Sections~\ref{sec:bg} and~\ref{sec:diag} show why smooth backgrounds, the shape of the initial loop, and the subsequent choice of infinitely many frequencies do not invalidate that calculation. Section~\ref{sec:visc} gives a quantitative viscous version.

\paragraph{Relation to earlier results.}
The double shear in \eqref{shear} goes back to DiPerna and Majda. Bardos and Titi analyzed its roughness and energy conservation \cite{bt}. Bardos, Titi and Wiedemann identified its Eulerian vanishing-viscosity selection \cite[Theorem~5]{btw}. Eyink already defines the filtered material-loop circulation in \cite[eqs.~(16)--(17)]{eyink} and studies the associated circulation flux \cite{eyinkShort,eyink}. A flux bound for a finite-length contour at H\"older exponent strictly above $1/2$ does not give our limit: our estimate is at $1/2$, and no length bound uniform in the filter width is assumed for the advected loops.

Differences of signed areas under convergent path approximations are familiar in rough integration. Imkeller and Pr\"omel's mixed lacunary sine and cosine paths have smooth partial sums whose areas can diverge \cite[Example~2.8]{ip}. Yang gives a fixed path of vanishing $2$-variation for which polygonal signed areas approach any prescribed extended real value along suitable partitions of vanishing mesh \cite[Example~38]{yang}. Nonstandard approximations of the It\^o map \cite{fo} and lifts of Weierstrass functions \cite{cs} give related examples and constructions. Rough transport driven by temporal signals \cite{chln} is a different problem. In a transport example, Colombo, Crippa and Sorella obtain distinct passive-scalar limits by mollifying one prescribed velocity in space and time \cite[Theorem~C]{ccs}; the limiting observable there is the scalar, not a circulation. Here both the signal in the line integral and the path on which it is integrated must come from the same spatial Gaussian convolution of a fixed Euler solution. These constraints dictate the moment calculation and the order in which the shear frequencies are chosen.

\section{Euler trajectories and the filtered observable}\label{sec:euler}
For continuous periodic $U,W$, write $w=W(x-tU(y))$. At each $y$, translation of the argument of $W$ solves $\partial_t w+U(y)\partial_xw=0$ in distributions. Testing this one-dimensional identity and integrating in $y,z$ proves the only nontrivial component of Euler in divergence form. The divergence is zero because $U$ is independent of $x$, the second component is zero, and $w$ is independent of $z$. The same translation identity for $W^2$, together with the stationary term $U^2$, gives
\[
 \partial_t e+\nabla\cdot(eu)=0,\qquad e=(U^2+w^2)/2.
\]
In particular no limiting argument about a dissipative term is required.

The particle starting at $(a,b,d)$ has position
\begin{equation}
 X(t,a,b,d)=(a+tU(b),b,d+tW(a)).
 \label{flow}
\end{equation}
Indeed $b$ is constant, then $x-tU(b)=a$ is constant, and hence $\dot z=W(a)$. This order proves uniqueness without an Osgood or Lipschitz hypothesis. Applying first the $z$-shear and then the $x$-shear in \eqref{flow} proves preservation of volume. For a smooth loop of labels, the integrals of $U(b)\dd a$ and $W(a)\dd d$ are ordinary integrals. The remaining terms in its circulation are
\[
 t\oint U(b)\,\mathrm dU(b)+t\oint W(a)\,\mathrm dW(a)=0.
\]
When $U,W$ have the regularities claimed, both self-pairings exist as Young integrals since $2\alpha,2\beta>1$. Equality follows also by telescoping squares: the sum of squared increments of either composed function vanishes as the mesh goes to zero. Thus the true circulation equals its initial value. This argument proves uniqueness of trajectories for this field, not uniqueness of weak Euler solutions for its initial data.

Let $P_\ell$ denote one-dimensional Gaussian convolution. Along the filtered trajectory from $(a,b,d)$, the horizontal coordinates are $(a+tP_\ell U(b),b)$. For independent standard normals $R,Z$, the vertical velocity and displacement there are
\begin{align}
 A(t,a,b)&=\E W\left(a+t[P_\ell U(b)-U(b+\ell R)]+\ell Z\right),\nonumber\\
 H_\ell(t,a,b)&=\int_0^t A(s,a,b)\dd s. \label{obs}
\end{align}
Periodicity permits Gaussian expectations on the line without an edge correction. In particular $Z$ accounts for smoothing in $x$. The $z$ convolution drops out exactly. For a planar closed loop $(a,b,0)$, the filtered horizontal pairing is $\oint(P_\ell U)(b)\dd a$ because $\oint P_\ell U\dd(P_\ell U)=0$. Thus
\begin{equation}
 \Gamma_\ell(C,t)=\oint (P_\ell U)(b)\dd a+\oint A(t,a,b)\,\mathrm dH_\ell(t,a,b).
 \label{loop}
\end{equation}
On $C_a$ only the second integral remains, namely $\int_0^{2\pi}A(t,a,y)\partial_y H_\ell(t,a,y)\dd y$. Uniform convergence of $A$ and $H_\ell$ does not itself control this pairing.

\section{An exact Gaussian cell}\label{sec:cell}
For now use one pair in \eqref{ladders}, with frequencies $N=K^7$ and $M=K^5$. Fix $\ell=c/N$, and let $r$ be normal with variance $c^2$. Define
\begin{align*}
 D(Y,r)&=(P_cV)(Y)-V(Y+r), & m_j(Y)&=\E D(Y,r)^j,\\
 F(t,Y;\phi)&=\E\sin(\phi+\rho tD(Y,r)),&
 H(t,Y;\phi)&=\int_0^t F(s,Y;\phi)\dd s .
\end{align*}
Here $m_1=0$. With $\phi=Ma+\phi_0$ and $\eta=\exp[-(cM/N)^2/2]$, \eqref{obs} becomes
\[
 A=M^{-\beta}(\eta F(t,Nb;\phi)-\sin\phi_0),\qquad
 H_\ell=M^{-\beta}(\eta H(t,Nb;\phi)-t\sin\phi_0).
\]
The factor $\eta$ is the exact Fourier multiplier of the $x$ filter. In a closed integral an additive constant times $\mathrm dH_\ell$ vanishes. Changing variables on $C_a$ therefore gives
\[
 \Gamma_{c/N}(C_a,t)=\eta^2\int_0^{2\pi}F(t,Y;\phi)\partial_Y H(t,Y;\phi)\dd Y .
\]
The potential growth of the derivative supplies $N$, which exactly compensates the amplitude product $M^{-2\beta}$. For numerical evaluation no time stepping is needed: $H=\E[t\,\sinc(\rho tD/2)\sin(\phi+\rho tD/2)]$, where $\sinc x=\sin(x)/x$ for $x\ne0$ and $\sinc(0)=1$.

Write $C_t(Y)=\E\cos(\rho tD)$, $S_t(Y)=\E\sin(\rho tD)$, and use a superscript $h$ for their time primitives. Since $D(-Y,-r)=-D(Y,r)$, $C_t,C_t^h$ are even and $S_t,S_t^h$ odd. Their self-pairings with the respective space derivatives vanish by parity. Expanding $F=\sin\phi\,C_t+\cos\phi\,S_t$ yields
\begin{align}
 \int_0^{2\pi}F\partial_Y H\dd Y &= k_c(t)\sin(2\phi),\nonumber\\
 k_c(t)&=\tfrac12\int_0^{2\pi}
      (C_t\,\partial_Y S_t^h+ S_t\,\partial_Y C_t^h)\dd Y . \label{kc}
\end{align}
Boundedness of $D$ and all of its $Y$ derivatives permits termwise differentiation and integration of the entire series in $t$. The even terms start with $1-(\rho t)^2m_2/2$ and the odd terms start with $-(\rho t)^3m_3/6$. A constant integrated against a periodic derivative contributes nothing. At total degree five in $\rho$, the two cross-terms have different time denominators. Integrating one by parts gives
\begin{equation}
 k_c(t)=-\rho^5t^6 I_c/288+O(\rho^7t^8),\qquad
 I_c=\int_0^{2\pi}m_2\,\partial_Y m_3\dd Y . \label{lead}
\end{equation}
Indeed the coefficient is $(1/4-1/3)/(2\cdot2!\,3!)$. If the velocity and its primitive involved only the same spatial profile, their pairing would be a self-integral and would vanish.

\section{A sign and a gap between two widths}\label{sec:sign}
\begin{lemma}\label{poly}
For $z=e^{-c^2}$ the moment in \eqref{lead} is
\begin{align}
 I_c&=\frac{3\pi\varepsilon}{4}z(1-z)^3(1+z)^2P_\varepsilon(z),\label{moment}\\
 P_\varepsilon(z)&=1+z+z^2+z^3+\varepsilon^2(3z^2+2z^3+8z^4+6z^5+
 8z^6+5z^7+6z^8+2z^9+2z^{10}).\nonumber
\end{align}
In particular $I_c>0$ for every $c>0$ and $\varepsilon>0$.
\end{lemma}
\begin{proof}
With $B=P_cV$, expand the centered powers to get $m_2=P_c(V^2)-B^2$ and $m_3=-P_c(V^3)+3B P_c(V^2)-2B^3$. Here is a finite coefficient computation of their pairing. Put $s=e^{-c^2/2}$ and let $v_{\pm1}=\pm1/(2i)$, $v_{\pm2}=\pm\varepsilon/(2i)$, all others zero. Use convolution $*$ for coefficient sequences and set $b_j=s^{j^2}v_j$, $d_j=s^{j^2}(v*v)_j$. Then, with $p,q$ the coefficients of $m_2,m_3$,
\[
 p_j=d_j-(b*b)_j,\qquad
 q_j=-s^{j^2}(v*v*v)_j+3(b*d)_j-2(b*b*b)_j.
\]
The integral is $2\pi\sum_{j=-4}^4ij\,p_{-j}q_j$. Substituting these four nonzero $v_j$, collecting the odd powers $\varepsilon,\varepsilon^3$ and dividing by $3\pi\varepsilon z(1-z)^3(1+z)^2/4$ gives respectively the coefficient lists $(1,1,1,1)$ in degrees $0$ through $3$ and $(3,2,8,6,8,5,6,2,2)$ in degrees $2$ through $10$. This is \eqref{moment}. All remaining factors are positive for $0<z<1$.
\end{proof}

For $\varepsilon=1/4$, let $D_0=5/2$ and $L_0=3$. The bounds $|D|\le D_0$ and $|\partial_Y D|\le L_0$ imply
\[
 \left|\int m_j\,\partial_Ym_k\dd Y\right|
 \le 2\pi k L_0D_0^{j+k-1}.
\]
In \eqref{kc} pair even $j\ge2$ with odd $k\ge3$, integrating one side by parts. The coefficient has absolute value at most $t(\rho t)^{j+k}/(2j!k!)$, since the difference of the two primitive denominators has modulus at most one. After removing degree five, put $x=2D_0\rho t$. Using $\sum_{j+k=n}k/(j!k!)=2^{n-1}/(n-1)!$ gives
\begin{equation}
 \left|k_c(t)+\rho^5t^6 I_c/288\right|
 \le \frac{\pi L_0}{2D_0}t\sum_{n\ge7}\frac{x^n}{(n-1)!}
 \le \frac{\pi L_0}{2D_0}t\,\frac{x^7e^x}{6!}. \label{rest}
\end{equation}
This bound is independent of $c$. For clarity, rational enclosures sufficient to distinguish the two widths are
\[
 I_1>15/100,\qquad 1/100<I_2<12/1000.
\]
They can be checked by taking $z_-=(1000/2719)^{c^2}$ and $z_+=(500/1359)^{c^2}$ in \eqref{moment}. Use $z_-$ in each increasing factor and $z_+$ in $(1-z)^3$ for the lower bound; reverse them for the upper bound, taking $157/50<\pi<22/7$. The bounds on $e$ follow by summing through $1/9!$ with tail at most $11/(10\cdot10!)$. At $\rho=10^{-4}$, $x\le1/2000$ and $e^x\le(1-x)^{-1}$. In particular the right side of \eqref{rest} is less than $2.06\cdot10^{-26}t^8$, while $\rho^5 I_2/288>3.47\cdot10^{-25}$ and $\rho^5(I_1-I_2)/288>4.79\cdot10^{-24}$. For $0<t\le1$, the errors scale at most as $t^8\le t^6$. One remainder is smaller than the leading magnitude for $k_2$, and \emph{two} remainders are smaller than the leading gap. Thus $k_1(t)<k_2(t)<0$ throughout $(0,1]$. Positivity of the moment alone would not prove the strict ordering of the exact histories.

Figure~\ref{fig:moment} compares the moment with the resulting enclosures for the circulation.
\begin{figure}[htbp]
\centering
\includegraphics[width=.98\linewidth]{figures/moment-gap.pdf}
\caption{\textbf{From the moment to the sign of the circulation.} Left: the closed form \eqref{moment} for $\varepsilon=1/4$, not a fitted curve. Right: at the proof amplitude $\rho=10^{-4}$, the rational bounds for $I_1,I_2$ and the remainder in \eqref{rest} enclose $-10^{24}k_c(1)$. Interval labels are rounded outwards. The bounds in the text give strict ordering throughout $0<t\le1$, not just at the displayed time.}
\label{fig:moment}
\end{figure}

\section{One pair above a smooth background}\label{sec:bg}
Fix smooth periodic backgrounds $B,J$. Replace $U,W$ by
\[
 U_N=B+\rho M^{-1}V(N\,\cdot),\quad
 W_M=J+M^{-\beta}\{\sin(M\,\cdot+\phi_0)-\sin\phi_0\}.
\]
At fixed $c$, all errors below are uniform in $a,b$ and $0\le t\le1$. Their constants may depend on $B,J,c$ but are not required to stay bounded as the background is changed.

\begin{lemma}\label{bg}
On every $C_a$, the one-stage circulation differs from $k_c(t)\sin(2Ma+2\phi_0)$ by $o(1)$ as $K\to\infty$. On a fixed smooth planar closed loop $C=(a,b,0)$ the corresponding defect is
\begin{equation}
 \Gamma_{c/N}(C,t)-\Gamma_\can(C,0)
 =\frac{k_c(t)}{2\pi}\oint_C\sin(2Ma+2\phi_0)\dd b+o(1).
 \label{geometric}
\end{equation}
The canonical circulation on the left is for the current profiles $U_N,W_M$.
\end{lemma}

\begin{proof}
Split \eqref{obs} into its high mode and its smooth part and likewise split the displacement. With $r$ of variance $c^2$, the high-mode phase after the exact $x$ convolution is $\phi+t[\rho D(Nb,r)+h(b,r)]$, where
\[
 h=M[(P_{c/N}B)(b)-B(b+r/N)] .
\]
The mean value theorem for $B$ and for $B'$ gives
\[
 |h|\le C(M/N)(1+|r|),\qquad
 |N^{-1}\partial_bh|\le C(M/N^2)(1+|r|).
\]
For example, insert $B(b)$ between the two terms in brackets and average the size of a Gaussian displacement for the first one. Differentiating at fixed $a$ commutes with the expectation on this smooth stage. Bounded derivatives of sine and cosine and Gaussian moments now give
\begin{align*}
 M^\beta A_H &= \eta F(t,Nb;\phi)-\sin\phi_0+O(M/N),\\
 M^\beta N^{-1}\partial_b H_H&=\eta\partial_Y H(t,Nb;\phi)+O(M/N),\\
 |\partial_a H_H|&\le C M^{1-\beta},\qquad |H_H|\le C M^{-\beta}.
\end{align*}
For the second line use $N^{-1}\partial_bD(Nb,r)=D_Y(Nb,r)$ and the corresponding estimate for $h$. Time integration on $[0,1]$ introduces no singular powers of $t$. In the full pairing one may drop the constant $-M^{-\beta}\sin\phi_0$ multiplying any exact displacement differential round a closed loop.

For the smooth part let $\xi=t[P_{c/N}U_N(b)-U_N(b+r/N)]+(c/N)Z$. Then $\E\xi=\E\partial_b\xi=0$. The increment of $B$ is $O((1+|r|)/N)$ and the scaled increment of the high profile is bounded by $C/M$. These estimates also apply to $N^{-1}\partial_b\xi$, using the bound for $h$ just proved. Consequently $\|\xi\|_{L^2(\mathbb P)}+\|N^{-1}\partial_b\xi\|_{L^2(\mathbb P)}\le C/M$. Taylor expansion gives $A_J=J(a)+r_J$ with
\[
 |r_J|+|\partial_a r_J|+N^{-1}|\partial_b r_J|\le C M^{-2}.
\]
The first two estimates expand $J$ and $J'$ at $a$. For the third write
$N^{-1}\partial_b r_J=\E[(J'(a+\xi)-J'(a))N^{-1}\partial_b\xi]$ and apply Cauchy--Schwarz. Thus $H_J=tJ(a)+h_J$, where $h_J$ obeys the same bounds.

We give the estimates on a general loop so that control of its tangential derivative is explicit. Constants may now depend on the total variations of $a,b$ in local lifts. The term $\oint J(a)\,\mathrm dH_H=-\oint H_H J'(a)\dd a$ is $O(M^{-\beta})$, as is the term with $A_H\dd(tJ(a))$. Mixed terms such as $\oint r_J\,\mathrm dH_H$ and $\oint A_H\,\mathrm dh_J$ are $O(NM^{-2-\beta})$ since $M\le N$. The low--low leading term is $t\oint J\dd J=0$, its cross terms with a remainder are $O(M^{-2})$ after integrating by parts against $J$, and its remainder--remainder term is $O(NM^{-4})$. These estimates tend to zero since $N=M^{2\beta}$. Finally $\oint(P_{c/N}U_N-U_N)\dd a=o(1)$, bounded by $C(N^{-1}+M^{-1})$ times the variation of $a$.

The high--high integral is left. Its direct $\dd a$ term is $O(M^{1-2\beta})=O(M/N)$. In the $\dd b$ term the scaled derivative and velocity approximations above leave an $O(M/N)$ error. After dropping the constant against the full exact differential, the surviving term is
\[
 \eta^2\oint_C Q(t,Nb,Ma+\phi_0)\dd b,\qquad
 Q(t,Y,\phi)=F(t,Y;\phi)\partial_YH(t,Y;\phi).
\]
The mean of $Q$ in $Y$ is $\overline Q=k_c(t)\sin(2\phi)/(2\pi)$ by \eqref{kc}. Choose the periodic $Y$-primitive $P$ of $Q-\overline Q$ with zero mean. By compactness, $\partial_\phi P$ is bounded uniformly in $t,Y,\phi$. Integrating $\mathrm dP$ on the closed loop gives the exact cancellation
\[
 \oint_C(Q-\overline Q)(t,Nb,Ma+\phi_0)\dd b
 =-\frac{M}{N}\oint_C P_\phi(t,Nb,Ma+\phi_0)\dd a.
\]
The primitive is periodic in both angles, so no lift introduces an endpoint term. Now $\eta^2\to1$. This proves \eqref{geometric}. For $C_a$, $\dd a=0$ and $\int\dd b=2\pi$ in the oriented lift, with constants independent of $a$, proving the first assertion.
\end{proof}

\paragraph{Which planar loop keeps the oscillation?}
Equation \eqref{geometric} involves only a Fourier coefficient of the signed measure obtained by pushing $\mathrm db$ forward under $a$. A vertical segment gives an atom of this measure. If the whole measure has an $L^1$ density, the Riemann--Lebesgue lemma instead makes the leading term vanish. We use two atoms with opposite oriented lengths and choose the phase so that their contributions add.

Figure~\ref{fig:loop} shows the orientation that keeps the two contributions from canceling.
\begin{figure}[htbp]
\centering
\includegraphics[width=.91\linewidth]{figures/oriented-loop.pdf}
\caption{\textbf{A contractible loop in label space} (schematic, not to scale). For odd $M$ the factor $\sin(2Ma+2\phi_0)$ changes sign from the left straight side to the right; the oriented increments in $b$ change sign as well. The two straight sides therefore contribute $2L$ together. The caps contribute $o(1)$ as $M\to\infty$, not zero at each finite frequency.}
\label{fig:loop}
\end{figure}

More explicitly, take vertical segments at $a=0$ and $a=\pi/2$ with the same endpoints in the $b$ coordinate, traversed upwards and downwards respectively. Close them in a single coordinate chart by smooth top and bottom arcs with strictly nonzero horizontal derivative in their interiors. For an explicit top cap let $g(s)=\exp[-1/(s(1-s))]$ for $0<s<1$, extended by zero at the ends. For $0\le s\le1$ set
\[
 a(s)=\frac{\pi}{2}\,\frac{\int_0^s g(r)\dd r}{\int_0^1 g(r)\dd r},
 \qquad b(s)=b_{\rm top}+h\sin(\pi s).
\]
Here $h>0$ and the side length $L$ are small enough to fit in the chart. This cap has $a'>0$ in the interior. At each end $b'\ne0$ and $a-a_{\rm end}$ is flat as a function of $b$, so the join to the straight side is smooth and regular. Reflect and traverse in reverse for the bottom cap. On each open arc, changing variables from its regular parameter to $a$ gives a density for $\dd b$ whose absolute integral is at most the total variation of $b$; endpoint singularities cause no atoms. By Riemann--Lebesgue, their Fourier coefficients at $2M$ tend to zero. Since $k_c$ is bounded on $[0,1]$, the cap errors after multiplication by $k_c(t)$ are uniform in time. On the straight sides the values of $\sin(2Ma+2\phi_0)$ are $1$ and $-1$ because $M$ is odd. Their oriented integrals sum to $2L$. Hence \eqref{geometric} converges to $(L/\pi)k_c$ on this loop, uniformly in time. This argument does not imply persistence under arbitrary bending of the sides.

\section{Locking the frequencies into a single field}\label{sec:diag}
At a \emph{fixed} smoothing width, uniform convergence of both profiles gives uniform convergence of \eqref{shear} on space-time: use the modulus of continuity of the limiting $W$ on the compact torus. If $u_n\to u$ uniformly, then
$\|\partial^jG_\ell*(u_n-u)\|_\infty\le\|\partial^jG_\ell\|_1\|u_n-u\|_\infty$ for $j=0,1,2$. The filtered horizontal positions and their label derivatives therefore converge by direct integration. In the vertical equation the first spatial derivatives are evaluated at those positions; their evaluation error is bounded by the uniform second-derivative bound times the position error, plus the first-derivative field error. Integration gives convergence of the vertical positions and their label derivatives as well. These constants can depend on $\ell$. Formula \eqref{observable} is therefore continuous as a map from the pair of profiles in the uniform norm to the circulation history. The continuity is uniform over $C_a$ because their lengths are equal. The initial circulation on the fixed smooth loop $C_*$ is an ordinary integral, hence is continuous in the same topology.

Start with zero profiles. At stage $m$ the preceding partial sums are smooth. Apply Lemma~\ref{bg} and the rounded rectangle calculation with those sums as background. Choose $K_m$ odd, large enough at once for $c=1,2$ that the errors in the translations and the contractible-loop target are less than $1/m$. At these two now fixed widths choose $\delta_m>0$ such that a change of the pair of profiles of uniform norm less than $\delta_m$ alters each tested history or defect by less than $1/m$. For each $j\ge2$ also require
\[
 \norm{\Delta U_j}_\infty+\norm{\Delta W_j}_\infty
   <2^{-j}\min(1,\delta_1,\ldots,\delta_{j-1}).
\]
This is compatible with the same step's asymptotic requirements: both amplitudes tend to zero with $K_j$. Also demand at least doubling of each frequency sequence. For every $m$ the sum of the later perturbations is less than $\delta_m$. The limiting pair in \eqref{ladders} consequently has error at most $2/m$ in each stage-$m$ test. This proves \eqref{uniform} and \eqref{contr}. Neither limit is deduced from a field that changes with the measurement index.

For completeness, for a geometric sequence of frequencies $n_j$ with $n_{j+1}\ge2n_j$ and $0<\gamma<1$, one has
\[
 \sum_j n_j^{-\gamma}\min(1,n_j |h|)\le C_\gamma |h|^\gamma .
\]
Split at $n_j=1/|h|$, bounding the first geometric sum by its largest term and the second by its first term. Applying this to $N_j,M_j$ yields $U\in C^\alpha$, $W\in C^\beta$. On the compact time interval,
\[
 |W(x-tU(y))-W(x'-tU(y'))|
 \le C\big(|x-x'|^\beta+|y-y'|^{\alpha\beta}\big)
\]
in local torus distances. This proves the claimed exponent $1/2$, closing the hypotheses of the Young calculation. The exponent is the balance of this construction, not a universal sharp threshold for circulation. The background lemma also permits starting with any prescribed smooth pair. Scaling the high $W$ profile by a fixed positive factor scales its high--high contribution by the square of that factor, while the mixed errors still vanish. Together with arbitrarily small positive $\rho\le10^{-4}$ and the uniform geometric H\"older estimates, this gives arbitrarily small $C^\alpha\times C^\beta$ perturbations of smooth shear data with two distinct filtered limits. It does not establish an open-set stability result.

\paragraph{Translation statistics.}
The frequencies $M_m$ are distinct integers. For each nonzero integer $j$, orthogonality gives, with normalized Lebesgue measure on the label circle,
\[
 \int_{\T}\left|\frac1n\sum_{m=1}^n e^{ijM_m a}\right|^2
       \frac{\dd a}{2\pi}=\frac1n .
\]
At $n=d^2$ Chebyshev's inequality and Borel--Cantelli give convergence to zero for almost every $a$, first at each rational positive tolerance and hence at all tolerances. Between successive squares the normalized sums differ from the preceding square's sum by $O(d^{-1})$. Intersect the full-measure sets for all $j\ne0$ and use trigonometric polynomial approximation to conclude equidistribution of $M_m a$ modulo $2\pi$ there. Thus the sine factors $\sin(2M_m a+2\phi_0)$ have cluster interval $[-1,1]$. The error in \eqref{uniform} is uniform in $t$, so the cluster histories are precisely those in Theorem~\ref{main}. For any bounded continuous test $f$ the empirical average at a fixed time tends to
\[
 (2\pi)^{-1}\int_0^{2\pi} f(k_c(t)\sin\theta)\dd\theta.
\]
This distribution has mean zero and variance $k_c(t)^2/2$. It concerns translation labels and deterministic sampling over the selected widths, not randomness of trajectories or a distribution on all smooth loops.

\section{The coupled viscous observation}\label{sec:visc}
\begin{proposition}
Let $u^\nu$ be the Navier--Stokes solution from the same shear data. In the dimensionless coordinates used here, for $0<\nu,\ell\le1$,
\[
 \sup_{0\le t\le1}\norm{u^\nu(t)-u(t)}_\infty\le C\nu^{1/4},\qquad
 \sup_{0\le t\le1}|\Gamma_\ell^{u^\nu}(C,t)-\Gamma_\ell^u(C,t)|
   \le C_C\nu^{1/4}\ell^{-3}
\]
for every fixed smooth initial loop $C$. Thus the translated-loop and contractible-loop conclusions persist for $\nu=\ell^{16}$. The total viscous dissipation on $[0,1]$ tends to zero.
\end{proposition}
\begin{proof}
For each $\nu>0$ the unique Leray--Hopf solution has the triangular form of \cite[Theorem~5]{btw}. Its horizontal velocity $U^\nu$ solves the one-dimensional heat equation from $U$. Its vertical velocity solves
\[
 \partial_t w^\nu+U^\nu(t,y)\partial_xw^\nu
     =\nu(\partial_{xx}+\partial_{yy})w^\nu,\quad w^\nu(0,x,y)=W(x).
\]
Heat averaging gives $\norm{U^\nu(t)-U}_\infty\le C(\nu t)^{\alpha/2}$. For independent standard Brownian motions $B^x,B^y$, the backward parabolic representation of $w^\nu(t,x,y)$ is the expectation of $W$ evaluated at
\[
 x+\sqrt{2\nu}B^x_t-\int_0^t U^\nu(t-s,y+\sqrt{2\nu}B^y_s)\dd s .
\]
For smooth data this follows by applying It\^o's formula backwards in time; uniform approximation of the two profiles passes it to the continuous data. Indeed at fixed $\nu$ uniform perturbations of $U$ change the integrated heat-smoothed drift uniformly, and uniform continuity of $W$ then controls the expectation. To compare with $W(x-tU(y))$, use the heat estimate and the spatial $\alpha$-H\"older bound of $U$. The expected absolute displacement of the arguments is bounded by
\[
 C\sqrt{\nu t}+C\int_0^t[(\nu(t-s))^{\alpha/2}
                      +(\nu s)^{\alpha/2}]\dd s\le C\nu^{\alpha/2}.
\]
Concavity of the $\beta$-power and the modulus of $W$ give $C\nu^{\alpha\beta/2}=C\nu^{1/4}$. Brownian motion represents only the parabolic equation here.

To estimate the observable, consider two bounded fields $(A_i(t,y),0,B_i(t,x,y))$ at uniform distance $\delta$. A spatial derivative of order $j$ after filtering costs at most $C_j\ell^{-j}$ in the uniform norm by the Gaussian derivative's $L^1$ bound, also for their difference. Write $Y_i=(x_i,y)$ for the filtered horizontal position as a function of the initial labels, and $D$ for a label derivative. Direct integration of $A_{i,\ell}(t,y)$ gives
\[
 |Y_1-Y_2|\le C\delta,\quad |DY_i|\le C\ell^{-1},\quad
 |DY_1-DY_2|\le C\delta\ell^{-1}.
\]
The vertical velocities $b_i=B_{i,\ell}(t,Y_i)$ differ by $O(\delta\ell^{-1})$. Differentiate with respect to labels. Write $G_i=\nabla B_{i,\ell}(t,\cdot)$. The three terms in $Db_1-Db_2$ are
\[
 [G_1(Y_1)-G_1(Y_2)]DY_1,\quad
 [G_1(Y_2)-G_2(Y_2)]DY_1,\quad G_2(Y_2)(DY_1-DY_2).
\]
They cost $O(\delta\ell^{-3})$, $O(\delta\ell^{-2})$, and $O(\delta\ell^{-2})$, respectively, including the factors on the right. Thus $|Db_1-Db_2|\le C\delta\ell^{-3}$; directly $|Db_i|\le C\ell^{-2}$. Integrating in time yields the same derivative bounds for the filtered vertical displacements. In the difference of the two line integrands in \eqref{observable}, multiply the along-flow velocity difference $O(\delta\ell^{-1})$ by a flow derivative $O(\ell^{-2})$, or multiply a bounded velocity by the derivative difference $O(\delta\ell^{-3})$. Integration gives $C\,\mathrm{length}(C)\delta\ell^{-3}$, uniform in particular over $C_a$. Substitution of $\delta=C\nu^{1/4}$ and $\nu=\ell^{16}$ makes this $O_C(\ell)$.

The viscous energy identity for this parabolic shear gives
$\nu\int_0^1\norm{\nabla u^\nu(t)}_2^2\dd t=(\norm{u(0)}_2^2-\norm{u^\nu(1)}_2^2)/2$. The identity follows first on positive-time intervals by the smooth equations, then down to zero by continuity in $L^2$. Uniform convergence and the Euler energy equality make the difference tend to zero.
\end{proof}
The proof compares filtered observables. It gives no assertion about taking $\ell\to0$ first at fixed $\nu$ and then sending $\nu\to0$, or about balanced viscous and filter scales.

\section{Finite-cell checks and scope}
The exact coefficient identity and rational estimates in Section~\ref{sec:sign} certify the choice $\rho=10^{-4}$. Figure~\ref{fig:finite} instead uses $\rho=1/2$ as a numerical illustration. Panel A evaluates \eqref{kc} at $t=1$, $\phi=\pi/4$ by periodic quadrature in $Y,r$ with an analytic time primitive and Fourier differentiation in $Y$. All six computed circulations are negative. For example, $k_1(1)\simeq-1.70102\times10^{-5}$ and $k_2(1)\simeq-1.12685\times10^{-6}$ at this illustrative amplitude. The quadrature does not certify the Taylor remainder there.
\begin{figure}[htbp]
\centering
\includegraphics[width=.98\linewidth]{figures/finite-diagnostics.pdf}
\caption{\textbf{Finite-cell diagnostics at $\rho=1/2$} ($\varepsilon=1/4$, $t=1$, $\phi=\pi/4$). Left: circulation magnitudes for six widths, before the finite-$K$ factor $\eta^2$. Right: absolute difference from the single-cell target at $c=1$ after adding the smooth background specified in the text; each point uses 64 slow cells, 128 fast nodes and 128 Gaussian nodes. The right-hand target is itself evaluated by quadrature; the plotted differences are not certified error bounds. These are neither proof-amplitude bounds nor simulations of an infinite ladder.}
\label{fig:finite}
\end{figure}

For $c=1$ and no background, the exact finite-$K$ area is the single-cell value multiplied by $\exp[-(cM/N)^2]$. With $B(y)=0.3\sin y+0.2\cos 2y$, $J(x)=0.4\cos x+0.2\sin 3x$, the computed $C_0$ values at $K=2,9,65$ are approximately $-2.51606\,10^{-5}$, $-1.70311\,10^{-5}$ and $-1.70102\,10^{-5}$. This check samples slow cells and resolves their fast variable; it is not a grid of $K^7$ points or a direct numerical simulation of Euler. Oddness is needed for the two straight sides in the contractible-loop proof, not for this vertical-loop check. At $\rho=1/4,1/8,1/16$ the computed ratios to the leading term at $c=1$ are $0.98931,0.99732,0.99933$. At phases $0,\pi/2$ the exact area vanishes by parity. Neither these finite tests nor an Eulerian viscosity-selection theorem replace the fixed-width continuity and tail argument.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. GPT-6 Astra and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}